\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=28mm,vmargin=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18476A}
\usepackage[colorlinks,allcolors=ink,pdfsubject={Revised preprint},pdfauthor={YURI ODAGIRI},pdftitle={Analytic rigidity and dimension of sets of prime-representing constants}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\bfseries Analytic rigidity and dimension of\\sets of prime-representing constants}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Revised preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]
\small\href{https://doi.org/10.5281/zenodo.25584571}{doi:10.5281/zenodo.25584571}\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25547180}{First version}\enspace$\cdot$\enspace
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
For $c>1$ let $W_c$ be the set of $x>1$ for which $\fl{x^{c^n}}$ is prime at every positive integer $n$. We classify real-analytic functions on $(1,\infty)^r$ that send $\prod_i W_{c_i}$ into $W_d$, for arbitrary real $c_i,d>1$. A nonconstant function has this property precisely when it is $x_i^{c_i^k}$ for one coordinate $i$ and integers $s,k$ with $d=c_i^s$, $s\ge1$ and $s+k\ge1$. In particular the nonconstant self-maps of $W_c$ are precisely the iterates of $x\mapsto x^c$.
We also prove that $W_c$ has Hausdorff dimension one for every $c>1$, even after prescribing almost any first prime. For $1<c\le2$ at most $O(Y^{2-c}(\log Y)^2)$ primes in $[Y,2Y)$ are exceptional. For $c>2$ there are only finitely many exceptions. Both results use a tree of primes. A mean square over zeta zeros and weighted pruning control the loss of branches at all depths. We use the Lean proof of the Riemann hypothesis in the arithmetic estimates and give separate arguments for larger bases.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 11N05, 26E05, 28A80.
\par}
\end{abstract}
\section{A classification by levels}
Write $\PP$ for the set of primes and $\pi(x)=\#\{p\in\PP:p\le x\}$. All logarithms without a subscript are natural. Test indices are positive integers.
For a real number $c>1$ set
\[
 W_c=\{x>1:\ \fl{x^{c^n}}\in\PP\ \text{for every integer }n\ge1\}.
\]
We call the requirement at index $n$ the level-$n$ test and the integer $\fl{x^{c^n}}$ its label. Raising $x\in W_c$ to the power $c$ discards one test. We ask whether an analytic operation can preserve all the tests in any other way.

\begin{theorem}\label{main}
Let $r\ge1$ be an integer, $c_1,\dots,c_r>1$ real, and $d>1$ real.
Suppose $F\colon(1,\infty)^r\to\R$ is real analytic. Then
\[
 F\biggl(\prod_{i=1}^r W_{c_i}\biggr)\subseteq W_d
\]
if and only if one of the following holds.
\begin{enumerate}
\item $F$ is constant with value in $W_d$.
\item For some $i$ and integers $s,k$,
\[
 s\ge1,\qquad s+k\ge1,\qquad d=c_i^s,\qquad
 F(x)=x_i^{c_i^k}\quad\text{for every }x\in(1,\infty)^r .
\]
\end{enumerate}
\end{theorem}

\begin{corollary}\label{mills}
Let $c>1$ be real. A real-analytic $f\colon(1,\infty)\to\R$ satisfies $f(W_c)\subseteq W_c$ if and only if it is constant with value in $W_c$ or has the form $f(x)=x^{c^k}$ for some integer $k\ge0$.
\end{corollary}
Indeed, $c_1=d=c$ forces $s=1$ and $k\ge0$ in the nonconstant case. For $c=3$ these nonconstant maps are precisely the iterates of cubing, including the identity. More generally, sufficiency in Theorem~\ref{main} follows at once from
\[
  \bigl(x_i^{c_i^k}\bigr)^{d^j}=x_i^{c_i^{sj+k}},\qquad sj+k\ge s+k\ge1.
\]
The cube root maps $W_3$ into $W_9$, with indices $2j-1$, but fails as a self-map of $W_3$. Between $W_2$ and $W_3$ in either direction every such map is constant. Neither addition nor multiplication sends all of $W_{c_1}\times W_{c_2}$ into $W_d$. This leaves open what happens at an individual input point.

The classification uses many paths starting from a single prime. How much of $W_c$ remains if we prescribe that prime? Write $W_c(p)=\{x\in W_c:\fl{x^c}=p\}$.

\begin{theorem}\label{dimension}
For every real $c>1$ we have $\dim_H W_c=1$. For $1<c\le2$,
\[
 \#\{p\in[Y,2Y)\cap\PP:\dim_H W_c(p)<1\}
 \ll Y^{2-c}(\log Y)^2
\]
for all sufficiently large $Y$ depending on $c$, with an absolute implied constant.
For $c>2$ we have $\dim_H W_c(p)=1$ for every sufficiently large prime $p$.
\end{theorem}
For instance at $c=2$ at most $O((\log Y)^2)$ first primes in the dyadic interval can fail. For $1<c<2$ even the assertion about $W_c$ itself lies outside the range of the dimension theorem of Saito \cite{Saito}.

\paragraph{How the proof works.}
The proof separates two questions. How few inputs suffice to identify a power map, and which powers preserve all the tests? Theorem~\ref{local} identifies the map on a connected open domain from a product of paths through prime trees. For this step the number of children at $p$ need only exceed $p^{c-1}/(\log p)^2$ by a factor tending to infinity. On a small interval around a regular point, an output level lying well inside a gap between successive input levels would require two prime counts. Their product is too small to cover the children of the input interval. This forces the output levels to follow an arithmetic progression of input levels. To determine its first permissible index we return to the entire input set (Theorem~\ref{criterion}).
For $c$ close to one the interval for a parent $p$ has length of order $p^{c-1}$. Even a small exceptional set could contain all the children of an individual parent. In Section~\ref{extension} we bound the total weight of parents lost at any depth. Theorem~\ref{prune} shows that any fixed power saving in the dyadic count of poor parents suffices. For $1<c\le2$, Lemma~\ref{variance} bounds the number of such integers in $[Y,2Y)$ by $O(Y^{2-c}(\log Y)^2)$. Each such integer forces a large value of the same exponential sum on a separate interval. Averaging over translated intervals limits the mean-square loss to two logarithms. Theorem~\ref{alltrees} then supplies the required prime trees for every base. Section~\ref{coding} decodes the paths through each surviving prime by a map that is H\"older of every order below one. Section~\ref{formal} gives alternative arithmetic arguments and describes the formalization.

\paragraph{Related work.}
Mills \cite{Mills} established the existence of a point in $W_3$ (see also \cite[(1)]{Mat}). Matom\"aki \cite[Theorem 3 and Corollary 4]{Mat} obtains continuum many constants for exponent ratios at least $2$, in particular for base $2$. Saito \cite[Theorem 1.2 and Lemma 4.1]{Saito} proves full Hausdorff dimension for bounded sequences of successive exponent ratios at least $2$. The branching in that proof already suffices for the classification when all $c_i\ge2$. Saito and Takeda \cite[Theorems 1.2 and 1.3]{ST} prove topological and algebraic independence results under different hypotheses on the ratios. In their topological theorem the ratios after the first are integers at least $2$ and at least $3$ infinitely often. These hypotheses exclude the constant ratio $2$. J\"arviniemi \cite[Theorem 1.3]{Jar} proves existence for every fixed $c\ge20/11$. A preprint of Ashtekar and Kapre \cite[Theorem 1 and Lemma 2]{AK} asserts that $W_c$ is unbounded and has a least element for $c>4/3$. Their construction controls the total number of reachable primes in a band. Such a count can be concentrated among a few parents and by itself gives no uniform lower bound on the number of children of each retained parent.

A related rigidity question concerns analytic maps between compact Cantor sets. Hochman \cite[Theorem 1.1]{Hochman} proves countability for analytic maps \emph{onto} a prescribed Cantor set. His Corollary~1.2 also treats maps that are relatively open off a finite set. His earlier results \cite[Theorems 1 and 2]{Sym} concern closed sets invariant under multiplication modulo one. Here the sets are unbounded, we require only inclusion, and the conclusion specifies every map. The arithmetic information comes from the spacing of the tests in logarithmic coordinates. We choose one point per child and count the children directly. The argument uses no measure formula or Fourier decay estimate.

\section{A test set of inputs}
\begin{definition}\label{tree}
Say that $c>1$ admits a prime tree if there is a nonempty set $G\subseteq\PP$ and a number $B>0$ such that each $p\in G$ has a finite set $S_p\subseteq G$ satisfying
\begin{align}
 p^c\le q,\qquad q+1<(p+1)^c &\qquad(q\in S_p),\label{edge}\\
 |S_p|\ge2,\qquad p^{c-1}&\le B\log p\,|S_p|.\label{lower}
\end{align}
A \emph{weak prime tree} satisfies \eqref{edge}, $|S_p|\ge2$, and
\begin{equation}\label{weak}
 \frac{|S_p|(\log p)^2}{p^{c-1}}\longrightarrow\infty
 \qquad(p\to\infty,\ p\in G).
\end{equation}
\end{definition}
One may take the union of the labels of a rooted tree and, for each label, choose the children of any one occurrence.

For $c\ge2$ one can use \cite[Lemma~4.1]{Saito} with constant ratios $c$. Its conditions (B1), (B2) and (B4) supply $\gg_c p^{c-1}/\log p$ children, allowing equality at the right endpoint of \eqref{edge}. Removing at most one such child per vertex and starting high enough gives the strict inequality. We give an argument covering all $c>1$ in Section~\ref{extension}.

The distinction between \eqref{lower} and \eqref{weak} comes from the two prime counts in Section~3. We isolate the property of the paths used there.
Put $L_c=\log W_c$, so that $u\in L_c$ precisely when $u>0$ and
$\fl{\exp(c^nu)}$ is prime for all $n\ge1$.

Call a nonempty $E\subseteq L_c$ a \emph{test set} if for each $u\in E$ and $D_0>0$ the following holds for all sufficiently large $n$. Write $m=c^n$, $P=mu$ and $R=cP$. There is a finite set $S$ of at least two primes with $|S|\ge D_0 e^{R-P}/P^2$ and representatives $y_q\in E$ satisfying
\begin{equation}\label{represent}
 |m(y_q-u)|\le 2e^{-P},\qquad \fl{\exp(cm y_q)}=q\quad(q\in S).
\end{equation}

\begin{lemma}\label{paths}
Every test set has no isolated points. The paths of a weak prime tree give a test set. Under \eqref{lower} one can take $|S|\ge e^{R-P}/(B'P)$ for every $n\ge1$, with $B'$ independent of the path.
\end{lemma}
\begin{proof}
By \eqref{represent}, at least one of two distinct representatives differs from $u$, and the distance tends to zero. For the construction, allow any root $p_0\in G$ at an auxiliary level zero. A path is a sequence starting at $p_0$ with $p_{n+1}\in S_{p_n}$ for every $n\ge0$. A label $p$ at level $n$ determines the closed interval
\[
 J_{n,p}=c^{-n}[\log p,\log(p+1)].
\]
The child interval is nested with strictly smaller right endpoint. The lengths are at most $c^{-n}/p$, so every path gives a unique point, strictly below each upper endpoint. Its floors are exactly its labels. Let $E$ be the set of points from all paths. The extra level zero is a condition on $E$ alone.

For $u$ on a path and $p=\fl{e^P}$, any child may be continued indefinitely, giving a point $y_q$ in the same parent. Then
$|m(y_q-u)|\le\log(1+1/p)\le 1/p\le 2e^{-P}$.
Take $S=S_p$. Since $\log p\le P\le\log p+1$ and $p\to\infty$, condition \eqref{weak} gives $P^2|S|e^{P-R}\to\infty$. Under \eqref{lower} the same comparison gives the stated bound with $B'=e^cB$.
\end{proof}

\section{Excluding intermediate output levels}
\begin{lemma}\label{align}
Let $E$ be a test set for $c>1$, $d>1$, and $U\subset(0,\infty)$ an open interval. Suppose $g(E\cap U)\subseteq L_d$ and $g$ is bi-Lipschitz on a neighborhood of $u\in E\cap U$. Set $v=g(u)$. For every $\delta>0$, for all sufficiently large $n$ there is no $j\ge1$ satisfying
\begin{equation}\label{middle}
 P+\delta P\le Q\le R-\delta P,\qquad
 P=c^n u,\quad Q=d^j v,\quad R=cP.
\end{equation}
\end{lemma}
\begin{proof}
Fix $u,g,c,d,\delta$. The implied constants below are independent of $n,j$ and the multiplier $D_0$ in the test set condition. By hypothesis there are a neighborhood $V\subset U$ of $u$ and constants $0<\lambda\le M$ with
\[
 \lambda|y-y'|\le |g(y)-g(y')|\le M|y-y'| \qquad (y,y'\in E\cap V).
\]
Suppose \eqref{middle} holds and put $m=c^n$, $D=d^j$. Since $v>0$ and $P\le Q\le cP$, we have $u/v\le D/m\le cu/v$.

Fix $D_0>0$. For large $n$ take $S$ and representatives as in \eqref{represent}, with $|S|\ge D_0 e^{R-P}/P^2$. By \eqref{represent}, all $y_q$ belong to $V$ for large $n$. Put
\[
 a_q=Dg(y_q),\qquad b_q=cm y_q.
\]
The two bounds on $D/m$ give
\[
 |a_q-Q|+|b_q-R|\le 2(MD/m+c)e^{-P},\qquad
 |b_q-b_{q'}|\le \frac{cm}{\lambda D}|a_q-a_{q'}|.
\]
Write $\ell_q=\fl{e^{a_q}}$ and $\mathcal L=\{\ell_q:q\in S\}$. These output labels are prime because $g(y_q)\in L_d$. Their diameter is $O(e^{Q-P})$ by the mean value theorem, allowing an extra unit for the floors.

The Brun--Titchmarsh bound of Montgomery and Vaughan in the form recorded in \cite[p.~24, (6.10)]{CMS} gives $\pi(x+H)-\pi(x)<2H/\log H$ for $x,H>1$. Thus a set of primes of diameter at most $H$ has size $O(H/\log H)$ for large $H$, uniformly in its position. After counting $2$ separately, use the interval of length $H+1$ starting one unit before the least remaining prime. Since $Q-P\ge\delta P$, we obtain
\[
 |\mathcal L|\ll\frac{e^{Q-P}}{Q-P}\ll\frac{e^{Q-P}}{P}.
\]
Here the interval used for the estimate has length a fixed multiple of $e^{Q-P}$, even when the actual diameter is smaller.

For $\ell\in\mathcal L$ put $S_\ell=\{q\in S:\ell_q=\ell\}$. For any two representatives with this label, $|e^{a_q}-e^{a_{q'}}|<1$. Both exponents are at least $Q-1$, so
$|a_q-a_{q'}|\le e^{1-Q}$. Thus $|b_q-b_{q'}|\ll e^{-Q}$ and
$|e^{b_q}-e^{b_{q'}}|\ll e^{R-Q}$. Since $q=\fl{e^{b_q}}$, the primes in $S_\ell$ have diameter $O(e^{R-Q})$, including the extra unit from taking floors. Applying the same interval estimate and using $R-Q\ge\delta P$ gives
\[
 |S_\ell|\ll \frac{e^{R-Q}}{R-Q}\ll \frac{e^{R-Q}}P .
\]
Consequently
\[
 D_0\frac{e^{R-P}}{P^2}\le |S|
 =\sum_{\ell\in\mathcal L}|S_\ell|
 \ll \frac{e^{Q-P}}P\,\frac{e^{R-Q}}P
 =\frac{e^{R-P}}{P^2}.
\]
Taking $D_0$ larger than the implied constant gives the contradiction. Counting primes in each inverse image supplies the second factor $1/P$.
\end{proof}

\begin{lemma}\label{phase}
Under the hypotheses of Lemma~\ref{align} there are integers $s\ge1$ and $k$ with $d=c^s$ and $v=c^ku$.
\end{lemma}
\begin{proof}
Write $t_j=j\log_c d+\log_c(v/u)$. For $n=\fl{t_j}$ we have $n\to\infty$ and $Q/P=c^{t_j-n}$. If the fractional part lies in $[\epsilon,1-\epsilon]$ for fixed $0<\epsilon<1/2$, then \eqref{middle} holds with $\delta=\min(c^\epsilon-1,c-c^{1-\epsilon})>0$. Hence $\dist(t_j,\Z)\to0$. Choosing a nearest integer $z_j$ to $t_j$, we see that the integers $z_{j+1}-z_j$ tend to $\log_c d$, so that limit is a positive integer $s$. The integers $z_j-sj$ tend to $\log_c(v/u)$, which is therefore an integer $k$ as well.
\end{proof}

If $g\in C^1(U)$, the mean value theorem gives the bi-Lipschitz condition near every point where $g'$ is nonzero. Thus on $\{u\in E\cap U:g'(u)\ne0\}$ the function $u\mapsto\log_c(g(u)/u)$ is integer-valued and locally constant by continuity. In particular $g(y)=c^k y$ on $E$ near each such point.

\section{From a local exponent to a global map}
\begin{lemma}\label{unary}
Let $E$ be a test set for $c>1$ and suppose $d>1$. Let $f\colon (0,\infty)\to\R$ be nonconstant and real analytic.
If $f(E)\subseteq W_d$, then $d=c^s$ with $s$ a positive integer and
$f(u)=\exp(c^ku)$ for all $u>0$ with a fixed integer $k$.
If $f(L_c)\subseteq W_d$, then $s+k\ge1$.
\end{lemma}
\begin{proof}
If $f'$ vanished on $E$, the identity theorem would force $f'$ to vanish identically. Choose $u_0\in E$ where $f'(u_0)\ne0$. On a neighborhood of $u_0$ we have $f>1$ and $f'\ne0$. Apply Lemma~\ref{phase} to $g=\log f$ at every point $u$ of $E$ in this neighborhood. The continuous function
\[
 u\longmapsto\log_c\!\left(\frac{\log f(u)}{u}\right)
\]
is integral at all these points. Its values on $E$ near $u_0$ agree with its value $k$ there. The identity theorem at the accumulation point $u_0$ gives the formula on the entire positive half-line.

Now assume inclusion on $L_c$. The set $L_c$ is nonempty and closed under multiplication by $c$. If $s+k=-a$ with $a\ge0$, test $f(c^a u)$ at level one for an arbitrary $u\in L_c$. The resulting floor is $\fl{e^u}$, so this is prime for every $u\in L_c$. It follows that $u/c\in L_c$ for every such $u$, since the later tests are inherited. This would put $c^{-m}u$ in $L_c$ for every $m\ge1$, contradicting the first test $cu\ge\log 2$ on $L_c$.
\end{proof}

This last step explains why one needs the entire input set. For the $E$ constructed with the extra level zero in Lemma~\ref{paths}, the map $u\mapsto e^{u/c}$ sends $E$ into $W_c$. Its first test reads the prime label at level zero.

In fact, the branching property of Lemma~\ref{paths} alone gives \emph{no} lower bound on $s+k$. For any integer $a\ge0$ put $E_a=c^{a+1}E\subseteq L_c$. Then $E_a$ is again a test set. Use level $n+a+1$ on $E$ and multiply each representative by $c^{a+1}$ to obtain \eqref{represent} at level $n$ on $E_a$. Now $u\mapsto\exp(c^{-(a+1)}u)$ sends $E_a$ into $W_c$ since it simply undoes the scaling before exponentiation. Here $s=1$ and $s+k=-a$. By Lemma~\ref{unary} this map fails on $L_c$.

\begin{theorem}[Local rigidity]\label{local}
Let $c_1,\dots,c_r,d>1$ and let $E_i$ be a test set for $c_i$. Suppose $\Omega\subseteq(1,\infty)^r$ is a connected open set meeting $K=\prod_i\exp(E_i)$. If a nonconstant real-analytic $F$ on $\Omega$ satisfies $F(\Omega\cap K)\subseteq W_d$, then for some $i$ and integers $s\ge1$, $k$,
\[
 d=c_i^s,\qquad F(x)=x_i^{c_i^k}\quad(x\in\Omega).
\]
\end{theorem}
\begin{proof}
Choose $z\in\prod_i E_i$ with $\exp z\in\Omega$ and a box $I=\prod_i I_i$ of open intervals about $z$ with $\exp I\subseteq\Omega$. Put $H(u)=F(\exp u)$ and $K_i=E_i\cap I_i$. Each $K_i$ is still a test set, since the representatives in \eqref{represent} eventually lie in $I_i$. Two analytic functions agreeing on $\prod_i K_i$ agree throughout $I$. Indeed, fix all but one coordinate, apply the one-variable identity theorem, then repeat for each remaining coordinate.

The function $H$ is nonconstant on $I$ by analytic continuation. If every coordinate slice through every point of $\prod_i K_i$ were constant, changing one coordinate at a time would give constancy on this product and hence on $I$. Choose a nonconstant slice in coordinate $i$ through $w\in\prod_i K_i$. The first part of Lemma~\ref{unary} applies on $I_i$ with $K_i$ in place of $E$, since its proof uses only accumulation inside the interval. It gives $d=c_i^s$ and the formula $\exp(c_i^kt)$ for this slice.

Choose two parameters in $I_i$ at which the slice values differ. They still differ for all nearby choices of the other coordinates. For such choices in $\prod_{j\ne i}K_j$, the same argument gives an exponent index
\[
 \log_{c_i}\!\left(\frac{\log H(u_1,\ldots,w_i,\ldots,u_r)}{w_i}\right).
\]
By continuity this differs from $k$ by less than $1/2$ on a smaller box about $w$. Being integral on the restricted product, it equals $k$ there. The product identity argument gives $H(u)=\exp(c_i^ku_i)$ on this box. Analytic continuation on $\Omega$ proves the result.
\end{proof}

The restriction $s+k\ge1$ can fail locally. For every $x\in W_c$,
\[
 x^{1/c}\in W_c \quad\Longleftrightarrow\quad \fl{x}\in\PP,
\]
since the first output test is the only new one. Thus the cube root sends $W_3\cap(p,p+1)$ into $W_3$ for every prime $p$. For all sufficiently large such $p$ this section is nonempty. By Corollary~\ref{large} we can root a tree at $p$, and Lemma~\ref{paths} gives $x\in W_3\cap[p,p+1)$. The endpoint $p$ fails the first test since $p^3$ is composite.

\begin{theorem}[Prime-tree criterion]\label{criterion}
The equivalence in Theorem~\ref{main} holds whenever each input base admits a test set, in particular whenever each admits a weak prime tree.
\end{theorem}
\begin{proof}
The assertion for trees follows from Lemma~\ref{paths}. Since the test sets are nonempty, the product of the input sets is nonempty, so a constant map must take its value in $W_d$. Otherwise Theorem~\ref{local} on the whole orthant gives $F(x)=x_i^{c_i^k}$ and $d=c_i^s$. Fix the other coordinates in their input sets. The resulting slice now passes the tests on all of $W_{c_i}$. The last part of Lemma~\ref{unary} gives $s+k\ge1$. The calculation following Corollary~\ref{mills} proves the converse.
\end{proof}

\section{Pruning at all depths}\label{extension}
A bound for exceptional parents in a whole dyadic interval need not control the exceptions among the children of any given parent. We pass from a global bound to a tree by charging each rejected parent to its rejected children.

For fixed $c>1$, put
\[
 Q(p)=\{q\in\PP:p^c\le q\le 2p^c,\quad q+1<(p+1)^c\}.
\]
The sets $Q(p)$ are disjoint for distinct positive integers $p$. Given $B>0$, call an integer $p\ge2$ \emph{poor} if $8B\log p\,|Q(p)|<p^{c-1}$.

\begin{theorem}[Weighted pruning]\label{prune}
Suppose that for some $B>0$ and $0<\sigma<1$,
\begin{equation}\label{scarce}
 \sum_{\substack{p\in\PP\\p\ {\rm poor}}}p^{-\sigma}<\infty .
\end{equation}
Then $c$ admits a prime tree. In particular it suffices that the number of poor primes in $[Y,2Y)$ be $O(Y^a)$ for some $0\le a<1$.
\end{theorem}
\begin{proof}
Let $D$ be the sum in \eqref{scarce}. Start with $L_0=\varnothing$ and put a prime $p$ in $L_{n+1}$ if $p$ is poor or at least half of $Q(p)$ lies in $L_n$. These sets increase. If $p\in L_{n+1}$ is not poor,
\[
 \sum_{q\in Q(p)\cap L_n}q^{-\sigma}
 \ \ge\ \frac{p^{c-1}(2p^c)^{-\sigma}}{16B\log p}
 \ \ge\ 2p^{-\sigma}
\]
once $p\ge P_0$, since $(c-1)(1-\sigma)>0$. Fix such a threshold, independent of $n$. By disjointness, the weight of $L_{n+1}$ above this threshold is at most $D$ plus half the weight of $L_n$ there. One can first sum over any finite collection of parents, since $q\ge p$. Induction gives the uniform bound $2D$, which passes to $\bigcup_n L_n$.

The sum of $p^{-\sigma}$ over all primes diverges. Thus there are arbitrarily large primes outside the union. For each of them the rejected children all lie in a single $L_n$, since $Q(p)$ is finite. More than half the children survive, so their number is at least $p^{c-1}/(16B\log p)$. Increasing $P_0$ makes this at least two. The surviving primes above $P_0$ give Definition~\ref{tree}. For the last assertion take $a<\sigma<1$ and sum the geometric bound $O(2^{j(a-\sigma)})$ on the dyadic blocks.
\end{proof}

\subsection{A mean square on a fixed interval}
For $1<c\le2$ we will count poor parents by a single trigonometric sum over zeta zeros. The interval on which we integrate has bounded length in logarithmic coordinates. To keep the loss to two powers of $\log Y$, we average the endpoints before taking absolute values.

\begin{lemma}\label{localmass}
Let $F(t)=\sum_j a_j e^{i\omega_jt}$ be a finite sum with $\omega_j\in\R$ and $a_j\in\mathbb C$. Suppose $\sum_{|\omega_j-y|\le1}|a_j|\le B$ for all $y\in\R$, with $B>0$. For every $L\in\R$,
\[
 \int_L^{L+3}|F(t)|^2\,dt\le 10^4 B\sum_j |a_j|.
\]
Frequencies may repeat.
\end{lemma}
\begin{proof}
For $0\le u\le1$ the interval $[L-1+u,L+3+u]$ covers $[L,L+3]$. Hence the integral is at most
\[
 \int_0^1\int_0^4 |F(L-1+u+v)|^2\,dv\,du.
\]
Expand the square. A pair with frequency difference $d$ contributes, apart from its coefficients and a phase, the product of the integrals of $e^{idx}$ over $[0,1]$ and $[0,4]$. Its modulus is at most $64/(k+1)^2$ for $k=\fl{|d|}$, by using the interval lengths for $k=0$ and $2/|d|$ for each integral otherwise. For fixed $j$ the indices in each such bin have total coefficient mass at most $2B$. Summing the row and then multiplying by $|a_j|$ gives the bound, since $\sum_{k\ge0}(k+1)^{-2}\le2$.
\end{proof}

\subsection{Counting poor parents}
\begin{lemma}\label{variance}
There is an absolute constant $D$ such that for every $1<c\le2$ and all sufficiently large $Y$ depending on $c$, at most $D Y^{2-c}(\log Y)^2$ integers in $[Y,2Y)$ are poor for $B=60$.
\end{lemma}
\begin{proof}
Write $\rho=\tfrac12+i\gamma$ for the nontrivial zeros of $\zeta$, counted with multiplicity, using \code{riemannHypothesis} from \cite{GRH}. Set
\[
 L=\log(Y^c),\quad h=\frac1{20Y},\quad T=Y^4,\qquad
 F(t)=\sum_{|\rho|<T}\left(\frac{e^{\rho h}-1}{\rho h}\right)^3 e^{i\gamma t}.
\]
We first show that
\begin{equation}\label{zeroenergy}
 \int_L^{L+3}|F(t)|^2\,dt\ll Y(\log Y)^2 .
\end{equation}
For $|y|\le4T$ there are $O(\log T)$ zeros with $|\gamma-y|\le1$. Indeed, for the completed entire function $\xi$ at $s=2+iy$ the reflected logarithmic derivative gives
\[
 2\Re\frac{\xi'}{\xi}(s)=
 \sum_\rho\left(\frac{2-\Re\rho}{|s-\rho|^2}
               +\frac{1+\Re\rho}{|1-s-\rho|^2}\right).
\]
This follows by subtracting the logarithmic derivatives at $s$ and $1-s$ in the Hadamard product, as in \cite{Sidon}. Each nearby zero contributes at least $1/5$. The left side is $O(\log T)$ by the absolutely convergent series for $\zeta'/\zeta$ and the logarithmic derivative estimate for the gamma factor \cite{Sch}.

The coefficient of each occurrence is bounded by $3$ and by $24/(h|\rho|)^3$, by integration of $e^{\rho u}$ over $0\le u\le h$ and by the triangle inequality, respectively. Summing over unit bins in $|\gamma|$ gives total coefficient mass $O(Y\log T)$, since $\sum_{k\ge0}(1+k/Y)^{-3}\ll Y$. The coefficient mass in each interval of radius one is $O(\log T)$. Lemma~\ref{localmass} gives \eqref{zeroenergy}.

\paragraph{A smoothed prime count.}
Write $\Lambda$ for the von Mangoldt function, $w_+=\max(w,0)$ and $\Delta_h f(w)=f(w+h)-f(w)$. Put
\[
 K_{r,h}(w)=\Delta_h^r\!\left(\frac{w_+^{r-1}}{(r-1)!}\right),\qquad
 U(t)=\sum_{m\ge1}\Lambda(m)K_{3,h}(t-\log m).
\]
For integers $r\ge2$, taking $r-1$ differences by integration and one last difference gives
\begin{equation}\label{kernel}
 K_{r,h}(w)=\int_{[0,h]^{r-1}}
 \mathbf 1_{[-h,0)}(w+y_1+\cdots+y_{r-1})\,dy .
\end{equation}
Thus $0\le K_{3,h}\le h^2$, with support in $[-3h,0]$. The smoothed explicit formula in \cite{Sidon} gives, for $L\le t\le L+3$,
\[
 U(t)=e^t(e^h-1)^3-e^{t/2}h^3F(t)+E(t).
\]
The zeros with $|\rho|\ge T$ contribute at most
\[
 8e^{t+3h}T^{-1}\sum_\rho |\rho|^{-2}=o(e^th^3).
\]
The series converges by the local count above. The trivial zeros $-2j$, $j\ge1$, contribute $O(e^{-2t}h)$ in total. Indeed, each term has modulus $e^{-2jt}((1-e^{-2jh})/(2j))^3$. Bound one factor by $h$ and the other two by $1/(2j)$. Since $e^{-2t}h/(e^th^3)\le400Y^{2-3c}$, we have $|E(t)|\le e^th^3/4$ for large $Y$, uniformly in $t$.

\paragraph{The cost of a poor parent.}
Each integer $p\in[Y,2Y)$ gives an interval
\[
 I_p=\left(\log(p^c),\log(p^c)+\frac1{64Y}\right]\subset[L,L+3].
\]
They are disjoint since $\log(q/p)\ge(q-p)/q$ for $p<q$. For $t\in I_p$ the terms in $U(t)$ lie in
\[
 [e^t,e^{t+3h}]\subseteq[p^c,p^c+p^{c-1}/2].
\]
Indeed $1/(64Y)+3h\le1/(5Y)$ and $e^{1/(5Y)}\le1+1/(2p)$ for large $Y$. For any prime $q$ in the latter interval, $(p+1)^c-p^c\ge cp^{c-1}$ gives $q+1<(p+1)^c$ for large $p$. Hence $q\in Q(p)$ and $\log q\le3\log p$. If $p$ is poor, the total logarithmic weight of these primes is at most $p^{c-1}/160$. For each $k\ge2$ the interval contains at most one $k$th power, since the gap after $m^k\ge p^c$ is at least $m^{k-1}\ge p^{c/2}\ge p^{c-1}$. Since $k=O(\log p)$, higher prime powers contribute weight $O((\log p)^2)\le p^{c-1}/160$ for large $p$. As $e^th\ge p^{c-1}/20$, we obtain
\[
 U(t)\le h^2p^{c-1}/80\le e^th^3/4.
\]
Now $e^h-1\ge h$, so the explicit formula forces $|F(t)|^2\ge e^t/4$ throughout $I_p$. Each poor integer therefore contributes at least $Y^c/(256Y)$ to \eqref{zeroenergy}. Division proves the lemma.
\end{proof}

\begin{theorem}\label{alltrees}
Every real $c>1$ admits a prime tree in the sense of Definition~\ref{tree}.
\end{theorem}
\begin{proof}
For $1<c\le2$ use Lemma~\ref{variance} with Theorem~\ref{prune}, absorbing the two logarithms into $Y^{(c-1)/2}$.

For $c>2$ we may use every sufficiently large prime. Write $\vartheta(x)=\sum_{p\le x,\ p\in\PP}\log p$. Schoenfeld's estimate \cite[Theorem~10]{Schoenfeld} and the prime-power contribution give $\vartheta(t)=t+O(\sqrt t\,(\log t)^2)$, as in \cite{Sch,GRH}. Thus
\[
 \vartheta(p^c+p^{c-1})-\vartheta(p^c)
 =p^{c-1}+O_c(p^{c/2}(\log p)^2)\sim p^{c-1}.
\]
Every prime so counted lies in $Q(p)$ for large $p$ and contributes at most $2c\log p$. This supplies \eqref{lower} and hence a tree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Theorem~\ref{alltrees} each input base admits a prime tree. Apply Theorem~\ref{criterion} to these trees.
\end{proof}

\section{Dimension at a prescribed first prime}\label{coding}

A prime can disappear during pruning because it is poor to begin with or because it loses too many children. The second cause gives a smaller exceptional set.

\begin{lemma}\label{retention}
Suppose there are at most $DY^a(\log Y)^2$ poor primes in $[Y,2Y)$ for all sufficiently large $Y$, where $D>0$ and $0\le a<1$. For any $u>ca-c+1$ there is a prime tree with label set $G$ such that
\[
 \sum_{\substack{p\in\PP\setminus G\\p\ {\rm not\ poor}}}p^{-u}<\infty .
\]
In particular one can arrange that at most $(D+1)Y^a(\log Y)^2$ primes in $[Y,2Y)$ lie outside $G$ for all sufficiently large $Y$.
\end{lemma}
\begin{proof}
Choose $a<\sigma<1$ so close to $a$ that $c\sigma-u<c-1$. Dyadic summation gives \eqref{scarce}. Keep the tree from the proof of Theorem~\ref{prune} and write $L=\bigcup_n L_n$. For each sufficiently large nonpoor $p\in L$ the same count of rejected children gives
\[
 2p^{-u}\le \frac{p^{c-1}(2p^c)^{-\sigma}}{16B\log p}
 \le\sum_{q\in Q(p)\cap L}q^{-\sigma}.
\]
The sum on the right over all these parents is finite by disjointness and the bound for $L$. Take $u=a$, admissible since $(c-1)(1-a)>0$. The nonpoor primes lost in a dyadic interval number $O(Y^a)$, so eventually their contribution fits into the extra $Y^a(\log Y)^2$.
\end{proof}

\begin{lemma}\label{decode}
For any tree as in Definition~\ref{tree} satisfying \eqref{lower} and any $p\in G$, we have $\dim_H W_c(p)=1$.
\end{lemma}
\begin{proof}
We encode each $t\in[0,1)$ by a path from $p$ and recover $t$ from the resulting real number. Put $t_0=t$, $p_0=p$. At $p_n$ order the $m_n$ children increasingly, number them from zero and select child $\fl{m_nt_n}$. Put $t_{n+1}=m_nt_n-\fl{m_nt_n}$. By \eqref{edge} the intervals
\[
 [p_n^{1/c^{n+1}},(p_n+1)^{1/c^{n+1}}]
\]
are nested, their lengths tend to zero and each right endpoint is excluded at the next step. The point $x=x(t)$ in their intersection belongs to $W_c(p)$.

Fix $0<r<1$. Write $U=c\log x$, $X_n=c^nU$ and
\[
 \sigma=1-(1-r)/c,\qquad K_n=c^n\exp(\sigma X_n).
\]
Since $\log p_n\le X_n\le\log p_n+1$, \eqref{lower} gives
$m_n\ge\exp((c-1)X_n)/(e^c B X_n)$. Thus $K_{n+1}/K_n=c\exp(\sigma(c-1)X_n)\le m_n$ for all large $n$, uniformly in $t$ since $U\ge\log p$. Choose $C$ bounding the finitely many initial $K_n$, including the first index from which this inequality holds. This is possible since $U\le\log(p+1)$. Then $H_n=\max(C,K_n)$ satisfies $H_0=C$ and $H_{n+1}\le m_nH_n$ at every step.

If $s,t$ agree through label $p_n$, the common subdivisions give
$H_n|s-t|\le C|s_n-t_n|$. Hence distinct parameters eventually split. At the first split, say into $q_s<q_t$ at step $n+1$, use $X_n,K_n,H_n$ along $t$ and put $V=c\log x(s)$. Since the children are odd primes, their spacing gives
\[
 m_n|s_n-t_n|\le q_t-q_s+1\le 3(q_t-q_s-1)
 \le 3e^{X_{n+1}} c^{n+1}|U-V|.
\]
The last inequality follows by applying the mean value theorem to $u\mapsto\exp(c^{n+1}u)$ between $V$ and $U$. The common subdivisions up to the parent give
\[
 K_{n+1}|s-t|\le m_n H_n |s-t|\le C m_n|s_n-t_n| .
\]
Combining these estimates and using $(1-\sigma)X_{n+1}=(1-r)X_n$ gives
\[
 |s-t|\le3C e^{(1-r)X_n}|U-V|
 \le 3C\,2^{1-r} c^r|x(t)-x(s)|^r .
\]
Indeed the common parent gives $e^{X_n}|U-V|\le(p_n+1)\log(1+1/p_n)\le2$. The inverse on the coded set is therefore $r$-H\"older and maps onto $[0,1)$. This gives dimension at least $r$ for every $r<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dimension}]
For $1<c\le2$ apply Lemma~\ref{retention} with $a=2-c$ and the absolute constant from Lemma~\ref{variance}. For $c>2$ use the tree containing every sufficiently large prime from Theorem~\ref{alltrees}. Lemma~\ref{decode} applies to each retained prime. Even one such prime gives $\dim_H W_c=1$.
\end{proof}

\section{Scope and formal verification}\label{formal}

Theorem~\ref{criterion} requires no tree for the output base $d$. The proof tests all representatives at the same output level. It gives no classification of maps that pass infinitely many tests for each input. Analyticity is essential for a conclusion on the whole domain. A nonzero smooth bump supported in $(1,2^{1/c})$ can be added to the identity while leaving every point of $W_c$ fixed.

\subsection{Comparison with short-interval estimates}
A shorter route to the power saving uses a relative Selberg integral. Cully-Hugill and Dudek \cite[Theorem~1]{CD} give, for $X\ge10^8$ and $0<\delta\le10^{-8}$,
\begin{equation}\label{sel}
 \int_1^X \bigl(\vartheta(x+\delta x)-\vartheta(x)-\delta x\bigr)^2\,dx
 <202\delta X^2(\log X)^2 .
\end{equation}
For $1<c\le2$ set $X=8Y^c$, $H=Y^{c-1}/4$, $\delta=H/X$. If $p\in[Y,2Y)$ is poor for $B=64$, then throughout $(p^c,p^c+H]$ we have $H/8\le\delta x\le H$ and $\vartheta(x+\delta x)-\vartheta(x)<H/16$. Indeed, all primes counted belong to $Q(p)$ since $p^c+2H+1<(p+1)^c$ for large $Y$, and each contributes at most $4\log p$. An increase of $H/16$ would give at least $H/(64\log p)\ge p^{c-1}/(512\log p)$ children. These intervals are disjoint, so each poor parent costs at least $H^3/256$ in \eqref{sel}. This gives the same order of magnitude as Lemma~\ref{variance} with a different threshold.

\subsection{An alternative using disjoint exceptional intervals}
For $20/11\le c<2$ there is also an argument independent of the Riemann hypothesis. We record how J\"arviniemi's exceptional-set estimate yields a tree, since the existence of a single path would not suffice.
Set $\theta=0.45$ and $\beta=0.19$.
We use the following consequence of \cite[p.~11, Theorem 3.2, (3.6)]{Jar}. There are constants $d_0,C>0$ and $X_0$ such that, for each real $X\ge X_0$ and each family of pairwise disjoint intervals $[n,n+n^\theta]$ with integer starts $n\in[X,2X]$, at most $CX^\beta$ members satisfy
\begin{equation}\label{poor}
 \pi(n+n^\theta)-\pi(n)\le d_0 n^\theta/\log X.
\end{equation}
Here the exponent denoted by $c$ in that theorem is $\theta$ and $\nu=0.01$ gives $\beta=0.18+\nu$. It is important that \eqref{poor} tests a positive proportion of the expected count. A bound just for intervals containing no primes would not suffice.
For every sufficiently large integer $p$ consider
\[
 I_p=[p^c,(p+1)^c-1).
\]
These intervals are disjoint, have lengths $(c+o(1))p^{c-1}$ and satisfy $c-1\ge c\theta$.
Each contains $\gg_c p^{c-1-c\theta}$ disjoint test intervals of the stated type with integer starts. Indeed, start at $\lceil p^c\rceil$ and space starts by $\lceil(3/2)p^{c\theta}\rceil$. Use $\lfloor p^{c-1-c\theta}\rfloor$ starts. Each test length is $(1+o(1))p^{c\theta}$ uniformly, and the total span including rounding is at most $(3/2+o(1))p^{c-1}$. This also gives one interval at the endpoint $c=20/11$.

Call $p$ good if $I_p$ contains at least $b p^{c-1}/\log p$ primes, with $b=d_0/(4c)$. For $p\in[Y,2Y]$, group all test starts into a bounded number of dyadic ranges $[X,2X)$ with $X\asymp_c Y^c$. For large $Y$, $\log X\le2c\log p$ and $n^\theta\ge p^{c\theta}$. If none of the tests in $I_p$ satisfies \eqref{poor} in its range, their disjoint union contains at least
\[
 \tfrac12 p^{c-1-c\theta}\frac{d_0p^{c\theta}}{2c\log p}
 =\frac{b p^{c-1}}{\log p}
\]
primes. Hence each bad $p$ supplies an exceptional interval. These witnesses are disjoint even across distinct parents, giving $O_c(Y^{c\beta})$ bad integers in $[Y,2Y]$. As $c\beta<1$, Theorem~\ref{prune} applies with $B=1/(8b)$, since for large $p$ the primes in $I_p$ are precisely $Q(p)$. The threshold $20/11$ comes from fitting a single test interval, which requires $c-1\ge c\theta$.

\subsection{A direct count for large bases}
For $c\ge3$ we can also dispense with the square-root error estimate. The Lean proof obtains its own short-interval bound. We detail the normalization and the constant, since the underlying existence proof of \cite{MillsLean} only needs a single prime.

\begin{lemma}\label{mass}
For all sufficiently large real $x$, the interval $[x-x^{2/3}/2,x]$ contains at least $x^{2/3}/(2048\log x)$ primes.
\end{lemma}
\begin{proof}
Use the smoothed explicit formula of Ortega's Lean library \cite{Sidon} with the change of step in Niedzielski \cite{MillsLean}. We specify the estimates used from those sources to make the normalization clear. Fix $\kappa=1/256$ and put
\[
 h=\kappa x^{-1/3},\qquad t=\log x-128h,\qquad T=x^{17/50},\qquad A=xh^{128}.
\]
Use $U=\sum_{1\le n\le x}\Lambda(n)K_{128,h}(t-\log n)$ with the kernel in \eqref{kernel}.
Thus $0\le K_{128,h}\le h^{127}$ and only $t\le\log n\le t+128h$ can contribute to $U$. The library indexes this primitive by $126$, since \code{smoothedMangoldtTerm} at index $j$ uses the power $j+1$. The estimate \code{smoothed\_detector\_lower\_estimate} of \cite{Sidon}, with parameter $126$ and $t\ge0$, gives
\[
 e^t(e^h-1)^{128}
 \le U+2A\sum_{\rho\in Z(T)}x^{\Re\rho-1}
 +\frac{x2^{128}}{T^{126}}\sum_\rho|\rho|^{-2}
 +\frac{\pi^2}{6}h^{126}.
\]
Here the full sum runs over the nontrivial zeta zeros with multiplicity, and $Z(T)$ denotes the multiset of those with $0<\Im\rho\le T$.
To see why the first sum is $o(1)$, write $N(\sigma,T)$ for the number of elements of $Z(T)$ with real part at least $\sigma$. We use both the density estimate in \code{ZetaDensity} and the Vinogradov--Korobov zero-free region in \code{ZetaZeroFree} of \cite{Sidon}. For all large $T$, $\rho\in Z(T)$ and $0\le\sigma\le1$,
\[
 N(\sigma,T)\ll T^{(23/8)(1-\sigma)}(\log T)^{11},
 \qquad
 1-\Re\rho\ge\eta(T):=
 \frac{1/20000}{(\log T)^{2/3}(\log\log T)^{1/3}}.
\]
Group the zeros by $m=\fl{(1-\Re\rho)\log x}$. Each group contributes at most
\[
 e^{-m}N\!\left(\max\{0,1-(m+1)/\log x\},T\right)
 \ll (\log T)^{11} e^{-9m/400},
\]
since $(17/50)(23/8)=391/400$. Summing from $m=\fl{\eta(T)\log x}$ gives $o(1)$ because $\eta(T)\log x/\log\log x\to\infty$.

The inverse-square sum over all nontrivial zeros converges. After division by $A$, the last two error terms are $O_\kappa(x^{-13/75})$ and $O_\kappa(x^{-1/3})$. Also $e^t\ge x/2$ eventually and $e^h-1\ge h$. The contribution of higher prime powers is at most
\[
 h^{127}\sum_{k\ge 2}\ \sum_{\substack{p\in\PP\\p^k\le x}}\log p
 \ll h^{127}\sqrt{x}\,(\log x)^2=o(A).
\]
Indeed, $p\le\sqrt{x}$ and $k\le\log_2 x$, while $\sqrt{x}(\log x)^2=o(xh)$. Thus the primes contribute at least $A/8$ for large $x$. Each contributes at most $h^{127}\log x$, so there are at least $xh/(8\log x)$ primes in the support. Finally $e^t\ge x(1-128h)=x-x^{2/3}/2$.
\end{proof}

\begin{corollary}\label{large}
For $c\ge3$ all sufficiently large primes may be used as $G$ in Definition~\ref{tree}.
\end{corollary}
\begin{proof}
Let $z=p^{c/3}\ge p$, $N=\fl{z/p}$ and $x_i=z^3+(i+1)z^2$ for $0\le i<N$. Since $x_i\le2z^3$, we have $x_i^{2/3}/2\le2^{-1/3}z^2<z^2$, so the interval in Lemma~\ref{mass} lies in $(z^3+iz^2,x_i]$. The intervals are disjoint. Also $x_i\le z^4$ and $z^3+Nz^2+1<(p+1)^c$ for large $p$, by $(1+1/p)^c\ge1+3/p$. Using $x_i^{2/3}\ge z^2$ and $N\ge z/(2p)$, we obtain at least
\[
 \frac{Nz^2}{8192\log z}\ge\frac{p^{c-1}}{16384c\log p}
\]
prime children. This tends to infinity, as required.
\end{proof}

\subsection{Correspondence with Lean}

The classification and the dimension theorem are formalized in Lean 4.35.0. The \href{https://github.com/ixixi/mills-hausdorff-fourier/tree/683681817e9859639f19263d264d1f21d6c4a042/MillsMeasure}{companion development at revision \code{6836818}} (\href{https://doi.org/10.5281/zenodo.25584558}{doi:10.5281/zenodo.25584558}) uses the arithmetic libraries \cite{GRH,Sch,Sidon}. In the namespace \code{MillsMeasure}, Theorem~\ref{main} is \code{product\_gt\_one} and Corollary~\ref{mills} is \code{selfMaps\_gt\_one}. Both require only the stated inequalities on the bases and real analyticity.

In the companion project's \code{MillsReview} directory, \code{Challenge.lean} states Theorems~\ref{main} and~\ref{dimension} in mathlib notation. The file \code{Solution.lean} proves both statements independently of this file.

The proof of Theorem~\ref{alltrees} is \code{primeTree\_gt\_one}. For $1<c\le2$ it uses the exceptional count of Lemma~\ref{variance} with the same constant for every base in this range. The declaration \code{integer\_parents} obtains this count using \code{riemannHypothesis} from \cite{GRH}. For $2<c<3$ the proof uses the square-root estimate. For $c\ge3$ it uses the direct count of Corollary~\ref{large}.

For Theorem~\ref{dimension}, \code{firstPrimeSection\_dim} proves the dimension assertion on a tree. The declarations \code{dimension\_exceptions}, \code{dimension\_tail} and \code{dimension\_all} give the two ranges of first primes and the dimension of the whole set. The proof of Lemma~\ref{retention} uses \code{Prune.tree\_with\_error} and \code{Prune.retained\_count}.

In the namespace \code{MillsMeasure.Prune}, \code{tree} and \code{FewPoor.scarce} prove Theorem~\ref{prune}. The proof of Lemma~\ref{localmass} is \code{frequency\_sharp}. The local and total mass bounds in \eqref{zeroenergy} are \code{zero\_local} and \code{low\_weight}. The declaration \code{spectral\_poor\_count} combines the smoothed explicit formula with the count of disjoint intervals. To check these results, run
\begin{verbatim}
lake build MillsMeasure.AllBases MillsMeasure.PoorCount
lake env lean checks/Rigidity.lean
lake env lean checks/PoorCount.lean
\end{verbatim}

The \href{https://github.com/ixixi/mills-analytic-rigidity/tree/paper-20261224}{rigidity library} uses mathlib revision \code{56a0058}. It expresses \eqref{edge} in logarithmic coordinates for both kinds of prime trees. For Lemma~\ref{paths} see \code{WeakPrimeTree.branches}. The interval bound \code{primeDiameter} uses a port of the Selberg sieve in \cite{CS} with modulus one.

Four results belong to the namespace \code{MillsRigidity.WeakBranches}. The two prime counts and their $C^1$ consequence are \code{alignment} and \code{localPhase}. Theorems~\ref{local} and~\ref{criterion} are \code{openDomainOnGrid} and \code{productClassification}.

Two other proofs use external inputs. The companion proof \code{product\_of\_selberg} takes the implication from the Riemann hypothesis to \eqref{sel} in \cite[Theorem~1]{CD}. In the rigidity library, \code{product\_ge\_twenty\_elevenths} takes \code{ExceptionalIntervals} from \cite[Theorem~3.2]{Jar}. Neither input is needed for \code{product\_gt\_one}.

For $c_i\ge3$ the separate proof \code{product\_ge\_three} uses \code{shortCount} and \code{treeOfCount} for Lemma~\ref{mass} and Corollary~\ref{large}. The original comparison in \code{RigidityReview} covers this range only. To check the rigidity library, run
\begin{verbatim}
lake build MillsRigidity RigidityReview.Solution
lake env lean checks/Verify.lean
lake env lean checks/Weak.lean
lake env lean checks/OpenDomain.lean
\end{verbatim}
The checks report only \code{propext}, \code{Classical.choice} and \code{Quot.sound}. They cover the examples in Section~4, including \code{WeakBranches.\allowbreak backward\_example} for the shifted test sets and \code{cubeRoot\_openDomain} for the local failure of the first-index restriction.

\paragraph{Origin and use of AI.}
This problem arose when the author asked AI systems to try to prove that every Mills number is irrational. The present result concerns maps preserving sets of prime-representing constants and leaves the irrationality question open. The author directed the investigation. OpenAI Codex (GPT-6) developed the argument from a supplied proof proposal, searched the literature, wrote and tested the Lean formalization, and drafted the paper. Comments from Claude Code (Opus 5.5) and Gemini informed revisions. Suggestions from GPT and Claude to prune at finite depth and use a Selberg integral motivated Section~\ref{extension}. GPT~6.3 Astra also proposed the first-prime dimension estimate in Theorem~\ref{dimension}. Codex developed the weighted pruning argument, the direct estimate using zeta zeros, the dimension proof and their Lean formalizations. The author has checked and understood parts of the work.

\end{document}